\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs}
\usepackage[margin=2.7cm]{geometry}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\M}{M_{0,n}}
\newcommand{\Sn}{\mathfrak S}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Aff}{\mathrm{Aff}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\PP}{\mathbb P^1}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\fac}[1]{\href{https://grothendieck.umontpellier.fr/#1.pdf}{folder~#1}}

\title[The tangent line at a marked point]{The tangent line at a marked point on $M_{0,n}/\mathfrak S_{n-1}$,\\ after a table of Grothendieck}
\author{Michel Hua}
\address{Independent researcher, Paris, France}
\email{michel@commutator.io}
\thanks{ORCID 0009-0002-8304-0683.}
\date{24 November 2026; revised 12 and 13 December 2026}

\begin{document}
\begin{abstract}
Let $L_n$ be the line bundle on $M_{0,n}$ whose fibre is the tangent line to $\mathbb P^1$ at the last marked point, and $L$ the tensor product of the tangent lines at all of them. We show that, in characteristic zero, the Picard group of the quotient stack $[M_{0,n}/\mathfrak S_{n-1}]$ is cyclic of order $(n-1)(n-2)$ for every $n \ge 3$, generated by $L_n$, and that $L$ has order $n-1$ in $\operatorname{Pic}[M_{0,n}/\mathfrak S_n]$. For even $n \ge 6$ the group was known, through the integral Chow ring computed by Edidin and Hu; for odd $n$ we have not found the algebraic statement in print, although the same numbers are classical in topology, as orders of abelianised mapping class groups of the sphere. The question comes from a table in Grothendieck's working notes, which gives these orders for four points and only guesses for five and six. The proof takes a few lines once the stack is written as monic squarefree polynomials modulo the affine group. An elementary version, with explicit trivialisations and fixed configurations, is formalised in Lean. Since the first version, M.~Planat has extended the result to all $n \ge 3$ in every characteristic, over any noetherian regular integral base; in characteristic~$2$ the order of $L_n$ is halved (arXiv:2612.15142).
\end{abstract}

\maketitle

\section{Introduction}

Let $k$ be a field of characteristic zero and $n \ge 3$. Let $\M$ be the moduli space of $n$ distinct ordered points $x_1, \dots, x_n$ on $\PP$, up to $\mathrm{PGL}_2$. For each $i$ the tangent lines $T_{x_i}\PP$ form a line bundle $L_i$ on $\M$, and we put $L = L_1 \otimes \dots \otimes L_n$. The symmetric group $\Sn_n$ acts on $\M$ by renumbering the points and acts compatibly on $L$; the subgroup $\Sn_{n-1}$ fixing the last point acts on $L_n$. This defines classes
\[
[L] \in \Pic[\M/\Sn_n], \qquad [L_n] \in \Pic[\M/\Sn_{n-1}],
\]
and the question is their order: the least $e \ge 1$ for which $L^{\otimes e}$, or $L_n^{\otimes e}$, has a nowhere-vanishing section compatible with the action.

\begin{theorem}\label{thm:main}
For every $n \ge 3$, over a field of characteristic zero:
\begin{enumerate}
\item $\Pic[\M/\Sn_{n-1}]$ is cyclic of order $(n-1)(n-2)$, generated by $[L_n]$;
\item $[L]$ has order $n-1$ in $\Pic[\M/\Sn_n]$.
\end{enumerate}
\end{theorem}

For $n = 4, 5, 6$ the orders are $3, 4, 5$ for $L$ and $6, 12, 20$ for $L_n$.

\subsection*{The source}
The University of Montpellier holds the mathematical papers that Alexandre Grothendieck left to Jean Malgoire, and publishes their facsimiles. Page~70 of its \fac{146}, \emph{Groupo\"ides de Teichm\"uller}, has a table which gives, for $n = 4, 5, 6$, the best exponent that makes $L$ and the $L_i$ trivial compatibly with the symmetric group. Its first row gives $(n-1)(n-2) = 6, 12, 20$. In the column $n = 4$ it gives $3$ for $L$ and $6$ for $L_i$, and both are right. The columns $n = 5$ and $n = 6$ hold only queried values: \emph{12\,?} for both bundles when $n = 5$, and \emph{20\,?} for $L$ and \emph{60\,?} for $L_i$ when $n = 6$. Below the table, a computation for $n = 5$ ends with $(L^4)^3 \simeq \mathcal O$, that is, $L^{\otimes 12}$ is trivial. Page~72 builds sections indexed by the three-element subsets of the points. For $n = 4$ it writes $L^{\otimes 6} \simeq 1$, which is true and weaker than the order~$3$. For $n = 5$ it writes $L^{\otimes 6} \simeq 1$ again (\emph{on trouve}, read on the facsimile for both $n$ and checked by a reader on 12 December 2026); this is false, since by Theorem~\ref{thm:main} $L$ then has order~$4$. The theorem completes the table. For $n = 5$ the queried $12$ is right for $L_5$, but it is not minimal for $L$, whose order is $4$. For $n = 6$ the orders are $5$ and $20$, not $20$ and $60$. In every column the order of $L_n$ is the number in the first row. Another folder states the case $n = 4$ over a general base. Page~22 of \fac{140-1}, a draft of the \emph{Longue Marche}, states as a lemma that $H^1(U_{0,3}, \Sn_3; \mathbb G_m) \cong \mathbb Z/6$, where $U_{0,3} = \PP - \{0, 1, \infty\}$ over a regular integral scheme $S$ with $\Pic S = 0$ whose generic point has characteristic $\neq 2$, and $\mathbb Z/3$ when that characteristic is~$2$. This group of $\Sn_3$-equivariant $\mathbb G_m$-torsors is $\Pic[M_{0,4}/\Sn_3]$ over~$S$. Over a $\mathbb Z[1/2]$-scheme the value $\mathbb Z/6$ also follows from \cite[Th.~1.1]{fultonolsson2010} through the $\mu_2$-gerbe $\mathcal M_{1,1} \to [M_{0,4}/\Sn_3]$ recalled below; the other cases of the lemma, a base on which $2$ is not invertible and generic characteristic~$2$, are not treated here. Planat has since proved both, over any noetherian regular integral base, with the class of the tangent line as generator \cite[\S5.1]{planat2026}.

\begin{table}[h]\centering
\caption{The table of \fac{146}, page~70, and the orders given by Theorem~\ref{thm:main}.}\label{tab:table}
\begin{tabular}{lcccccc}
\toprule
& \multicolumn{2}{c}{$n = 4$} & \multicolumn{2}{c}{$n = 5$} & \multicolumn{2}{c}{$n = 6$}\\
& $L$ & $L_n$ & $L$ & $L_n$ & $L$ & $L_n$\\
\midrule
Page 70 & 3 & 6 & 12\,? & 12\,? & 20\,? & 60\,?\\
Theorem~\ref{thm:main} & 3 & 6 & 4 & 12 & 5 & 20\\
\bottomrule
\end{tabular}
\end{table}
\begin{figure}[htbp]
\centering
\resizebox{0.7\linewidth}{!}{
\begin{tikzpicture}[pencil/.style={black!45}, struck/.style={black!35}, mark/.style={circle,draw,inner sep=1.3pt}, pt/.style={circle,fill,inner sep=0.9pt}, opt/.style={circle,draw,fill=white,inner sep=1.1pt},x=1mm,y=1mm,line cap=round,line join=round,font=\scriptsize]
\draw (14.5,-9) -- (25,-8.5);
\draw (14.5,-9) -- (13,-3);
\draw (14.5,-9) -- (16,-2.5);
\draw (25,-8.5) -- (24,-3.5);
\draw (25,-8.5) -- (27,-3);
\draw (25,-8.5) -- (28.5,-3.5);
\node[inner sep=1pt] at (11,-3.5) {\scriptsize $5$};
\draw (18,-12) -- (31,-27);
\draw (20.5,-36.5) -- (28.5,-13.5);
\node[pt] at (21.5,-16) {};
\node[pt] at (23,-29.5) {};
\node[pt] at (21.5,-32.5) {};
\node[pt] at (21,-35) {};
\node[inner sep=1pt] at (17.5,-14) {\scriptsize $5^*$};
\node[inner sep=1pt] at (20,-18.5) {\tiny $i$};
\node[inner sep=1pt] at (12,-24) {\scriptsize $1\leqslant i\leqslant 4$};
\draw (49,-23) -- (68,-20);
\draw (49,-23) -- (48,-15.5);
\draw (49,-23) -- (51,-14);
\draw (59.5,-21.5) -- (59,-14);
\draw (68,-20) -- (67,-12.5);
\draw (68,-20) -- (72.5,-13);
\draw (45,-27.5) -- (53,-42);
\draw (46,-38.5) -- (78.5,-34.5);
\draw (70.5,-43.5) -- (75,-24.5);
\node[pt] at (46.5,-30) {};
\node[pt] at (48,-33.5) {};
\node[pt] at (62.5,-36) {};
\node[pt] at (73.5,-29) {};
\node[pt] at (74.5,-25.5) {};
\node[inner sep=1pt] at (92,-23.5) {\scriptsize $\mathbb{P}$};
\end{tikzpicture}}
\caption{Page~67 of \fac{146}, three pages before the table: configurations of stable curves sketched beside the compactifications $M_{0,5} \hookrightarrow \hat M_{0,5}$, redrawn by the edition from the facsimile.}\label{fig:p67}
\end{figure}

\subsection*{What was known}
The stack $[\M/\Sn_n]$ is the stack of smooth binary forms of degree $n$ up to scalars, modulo $\mathrm{PGL}_2$. Arsie and Vistoli computed the Picard groups of stacks of smooth cyclic covers of projective spaces from such presentations by forms \cite[Th.~5.1]{arsievistoli2004}. For $n = 2g+2$ with $g \ge 2$, Gorchinskiy and Viviani identify $[\M/\Sn_n]$ with the stack $\mathcal D_{2g+2}$ of $\PP$-bundles with an \'etale divisor of degree $2g+2$, and find $\Pic \mathcal D_{2g+2} \cong \mathbb Z/2(n-1)$ \cite[Prop.~3.4, Th.~3.6]{gorchinskiyviviani2008}. The order of $[L]$ follows from these methods in a few lines (Remark~\ref{rem:sn}), but we have not found it stated. For $n = 2g+2$ and $g \ge 2$, Edidin and Hu compute the integral Chow ring of $[M_{0,2g+2}/\Sn_{2g+1}]$ over an algebraically closed field of characteristic not dividing $2g+2$, which they present as binary forms with one marked root, as $\mathbb Z[l]/(2g(2g+1)\,l)$ \cite[Th.~1.3]{edidinhu2025}, building on Pernice's description of the stack of $1$-pointed hyperelliptic curves \cite{pernice2022}. So, over such a field, $\Pic[\M/\Sn_{n-1}]$ is cyclic of order $(n-1)(n-2)$ for even $n \ge 6$. Their generator is written in terms of characters of a torus \cite[Th.~5.8]{edidinhu2025}, and its identification with $L_n$ is not stated. For $n = 4$, sending an elliptic curve $E$ to $E/\{\pm1\} \cong \PP$, with the origin as last point, makes $\mathcal M_{1,1}$ a $\mu_2$-gerbe over $[M_{0,4}/\Sn_3]$. Pulling back along it is injective on Picard groups, and its image consists of the classes on which $\mu_2$ acts trivially. Since $\Pic \mathcal M_{1,1} = \mathbb Z/12$ is generated by the Hodge bundle $\lambda$, on which $-1$ acts by $-1$ \cite{mumford1965,fultonolsson2010}, the image is $2\mathbb Z/12 \cong \mathbb Z/6$, and $L_4$ pulls back to $T_0E^{\otimes 2} \cong \lambda^{-2}$, of order~$6$. For odd $n$ we found no printed statement. D.~Edidin confirms that their paper treats only the even case and that he knows no reference for the odd one \cite{edidin2026}. The author asked the question on MathOverflow (\href{https://mathoverflow.net/q/516243}{question 516243}) and posted the argument of Section~\ref{sec:stack} as an answer.

The numbers themselves were not new. Let $\Gamma_n$ be the mapping class group of the sphere with $n$ marked points, and $\Gamma_n^\bullet$ the subgroup fixing the last one. The abelianisation of $\Gamma_n^\bullet$ is $\mathbb Z/(n-1)(n-2)$ \cite[Lem.~2.2]{bigelowbudney2001}, the order of Theorem~\ref{thm:main}, and that of $\Gamma_n$ is $\mathbb Z/(n-1)\gcd(2,n)$ \cite[\S5.1.3]{farbmargalit2012}, which for even $n$ is the order $2(n-1)$ that Gorchinskiy and Viviani find for the Picard group. Michel Planat pointed this out; our search, phrased in algebraic geometry, had missed it. We do not compare the two sides here. Over $\mathbb C$ the comparison goes through first Chern classes, as in Hain \cite[\S5]{hain1995} and Kordek \cite{kordek2016} for other moduli problems, and it does not by itself identify the generator with~$L_n$.

\subsection*{Note added in revision}
After the first version of this article, M.~Planat extended Theorem~\ref{thm:main} to arbitrary characteristic \cite[Th.~1]{planat2026}. Over a noetherian regular integral base $S$ and for every $n \ge 3$, $\Pic[M_{0,n,S}/\Sn_{n-1}] = \Pic(S) \oplus \mathbb Z/N$ with $N = (n-1)(n-2)/e$, the cyclic summand generated by $[L_n]$, and $\Pic[M_{0,n,S}/\Sn_n] = \Pic(S) \oplus \mathbb Z/M$ with $M = (n-1)\gcd(2,n)/e$, where $e = 2$ when $2 = 0$ on $S$ and $e = 1$ otherwise; the order of $[L]$ is $n-1$, except $(n-1)/2$ for odd $n$ when $e = 2$. For $e = 1$ these are the orders of Theorem~\ref{thm:main}. In characteristic~$2$ the orders for $n = 4, 5, 6$ become $3, 2, 5$ for $L$ and $3, 6, 10$ for $L_n$, so the entry~$6$ of the table for $L_4$ would read~$3$ there. His \S5.1 also proves the two cases of the lemma of \fac{140-1} left open above. The arithmetic of his Theorem~1 and Table~1, once the identifications of the Picard groups are granted, has been checked in Lean in the repository named in Section~\ref{sec:elementary} (pull request~\#106, merged on 13 December 2026, commit \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/commit/e592be3edc23230594a3b24297e5727062deb418}{\texttt{e592be3}}).

\section{The stack as polynomials modulo the affine group}\label{sec:stack}

Put $m = n - 1 \ge 2$. Since $\mathrm{PGL}_2$ acts transitively on $\PP$, we may send the last point to $\infty$; its stabiliser is the affine group $\Aff = \Ga \rtimes \Gm$, acting on $\mathbb A^1$ by $x \mapsto ax + b$, and the other $m$ points, unordered, are the roots of a monic squarefree polynomial of degree $m$. Taking the slice $x_n = \infty$ gives an isomorphism of stacks
\[
[\M/\Sn_{n-1}] \;\cong\; [U_m/\Aff],
\]
where $U_m \subset \mathbb A^m$ is the open set of monic squarefree polynomials $x^m + c_1x^{m-1} + \dots + c_m$, on which $\Aff$ acts by substitution (Figure~\ref{fig:slice}). Indeed, the space of ordered $n$-tuples of distinct points of $\PP$ is $\mathrm{PGL}_2 \times^{\Aff} C_m$, where $C_m \subset \mathbb A^m$ is the space of ordered $m$-tuples of distinct points of $\mathbb A^1$, so that $[\M/\Sn_{n-1}] \cong [C_m/(\Aff \times \Sn_m)] \cong [U_m/\Aff]$, the map $C_m \to U_m$ that sends the roots to their monic polynomial being an $\Sn_m$-torsor \cite[Lemma~3]{planat2026}.

The translations $\Ga$ act freely, and every orbit meets the closed set $c_1 = 0$ exactly once, since $m$ is invertible in $k$: replacing $f(x)$ by $f(x - c_1/m)$ centres the roots. So
\[
[U_m/\Aff] \;\cong\; [V_m/\Gm], \qquad V_m = \bigl\{x^m + c_2x^{m-2} + \dots + c_m \text{ squarefree}\bigr\} \subset \mathbb A^{m-1},
\]
where $t \in \Gm$ acts by $x \mapsto tx$, that is, on the coefficient $c_j$ with weight $j$. The complement of $V_m$ in $\mathbb A^{m-1}$ is the discriminant hypersurface $\disc = 0$. As a function of the roots, $\disc = \prod_{i<j}(r_i - r_j)^2$ is homogeneous of degree $m(m-1)$, so it is a semi-invariant of weight $m(m-1)$. It is irreducible in $k[c_2, \dots, c_m]$. Indeed, the discriminant of the generic monic polynomial is irreducible in $k[c_1, \dots, c_m]$ and invariant under translation of the roots: in $k[r_1, \dots, r_m]$ the $r_i - r_j$ are pairwise non-associated primes permuted transitively by $\Sn_m$, so a symmetric factor of $\prod_{i<j}(r_i - r_j)^2$ has the same multiplicity $0$, $1$ or $2$ at every pair, and $1$ is excluded since a transposition changes the sign of the Vandermonde product and $2 \ne 0$; as $k[c_1, \dots, c_m] = k[r_1, \dots, r_m]^{\Sn_m}$, the discriminant is irreducible \cite[Lemma~4]{planat2026}. This is checked in Lean over every domain in which $2 \ne 0$, for $m \ge 2$ (\texttt{MvPolynomial.irreducible\_esymmAlgEquiv\_symm\_vandermonde\_sq}, in the \href{https://github.com/LeanPool/lean-pool}{lean-pool} library, pull request~1287). Since $m$ is invertible, $k[c_1, \dots, c_m] = k[c_1, c'_2, \dots, c'_m]$, where the $c'_j$ are the coefficients of the centred polynomial $f(x - c_1/m)$, and the discriminant is the same polynomial in $c'_2, \dots, c'_m$, so it stays irreducible there.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05, >=stealth]
\begin{scope}
\draw[black!35] (0,1) circle (1);
\draw[black!70] (-3.2,0) -- (2.2,0) node[right] {\footnotesize $\mathbb A^1$};
\fill (0,2) circle (1.8pt); \node[above=1pt] at (0,2) {\small $x_n = \infty$};
\foreach \px/\py/\r/\l in {-0.94/1.342/-2.856/1, -0.819/0.426/-1.041/2, 0.342/0.06/0.353/3, 0.94/0.658/1.4/4} {
  \draw[black!30] (0,2) -- (\r,0);
  \fill (\px,\py) circle (1.4pt);
  \fill (\r,0) circle (1.6pt);
  \node[below=2pt] at (\r,0) {\footnotesize $r_{\l}$};
}
\node at (-0.45,-0.9) {\small (a) $\PP$, projected from $x_n$};
\end{scope}
\begin{scope}[xshift=6.9cm]
\draw[black!70] (-2.6,0) -- (2.6,0) node[right] {\footnotesize $\mathbb A^1$};
\draw (0,0.12) -- (0,-0.12); \node[below=3pt] at (0,0) {\footnotesize $0$};
\foreach \r/\l in {-2.32/1, -0.505/2, 0.889/3, 1.936/4} {
  \fill (\r,0) circle (1.6pt);
  \draw[->,thick] (\r,0) -- (\r+0.42,0.42);
}
\node[align=left, anchor=west] at (-2.6,1.45) {\footnotesize $x \mapsto x + b$: \ $c_1 = -\textstyle\sum r_i \mapsto c_1 - mb$};
\node[align=left, anchor=west] at (-2.6,0.95) {\footnotesize $x \mapsto tx$: \ $c_j \mapsto t^j c_j$, \ $T_{r_i}\PP \mapsto t$, \ $T_\infty\PP \mapsto t^{-1}$};
\node at (0,-0.9) {\small (b) centred roots, $\sum r_i = 0$};
\end{scope}
\end{tikzpicture}
\caption{The slice of Section~\ref{sec:stack} for $n = 5$. (a) With the last point at $\infty$, the other points become four roots on the affine line. (b) Translations move $c_1$ freely, so one may centre the roots; the scalings that remain act on the coefficient $c_j$ with weight $j$, on each tangent line at a root (arrows) with weight $1$, and on the tangent line at $\infty$ with weight $-1$.}\label{fig:slice}
\end{figure}

\begin{lemma}\label{lem:pic}
$\Pic[V_m/\Gm] \cong \mathbb Z/m(m-1)$, generated by the line bundle attached to the character $t \mapsto t$.
\end{lemma}

\begin{proof}
Since $V_m$ is open in an affine space, $\Pic V_m = 0$, so a $\Gm$-linearised line bundle on $V_m$ is the trivial bundle with a linearisation. A linearisation is a unit $\phi(t, x)$ of $\mathcal O(\Gm \times V_m) = \mathcal O(V_m)[t^{\pm 1}]$ satisfying the cocycle rule. As $\disc$ is irreducible, the units of $\mathcal O(V_m)$ are the $c\,\disc^j$ with $c \in k^\times$, so $\phi = c\,\disc(x)^j\,t^a$, and $\phi(1, x) = 1$ forces $c = 1$ and $j = 0$. So every linearisation is a character $t \mapsto t^a$. Two characters $t^a$ and $t^b$ give isomorphic bundles exactly when there is a unit $u$ on $V_m$ with $u(t\cdot x) = t^{b-a} u(x)$, that is, a semi-invariant unit of weight $b - a$. The units $c\,\disc^j$ have weights $j\,m(m-1)$. Hence $\Pic[V_m/\Gm] = \Pic^{\Gm}(V_m) \cong \mathbb Z/m(m-1)$, generated by the character of weight~$1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In the model $[U_m/\Aff]$ the last point is $\infty$. In the coordinate $u = 1/x$ at $\infty$, the map $x \mapsto ax + b$ is $u \mapsto u/(a + bu)$, whose derivative at $u = 0$ is $a^{-1}$; so $\Gm$ acts on $T_\infty\PP$ through the character of weight $-1$, and $[L_n]$ corresponds to $-1 \in \mathbb Z/m(m-1)$. It generates the group, which proves~(1).

At a finite root $r$, the derivative of $x \mapsto ax + b$ is $a$, so each $T_{r_i}\PP$ has weight $+1$, and the pull-back of $L$ to $[\M/\Sn_{n-1}]$ has weight $m - 1 = n - 2$. Its order in $\mathbb Z/(n-1)(n-2)$ is $n - 1$, so the order of $[L]$ is a multiple of $n - 1$. Conversely, write the points as vectors $v_i \in k^2 \smallsetminus \{0\}$ and $[v_iv_j] = \det(v_i, v_j)$. Since $T_{\langle v\rangle}\PP \cong \operatorname{Hom}(\langle v\rangle, k^2/\langle v\rangle) \cong \langle v\rangle^{\otimes -2} \otimes \det k^2$, and since the centre of $\mathrm{GL}_2$ acts trivially on $\langle v\rangle^{\otimes -2} \otimes \det k^2$, descent along the $\Gm^n$-torsor of vectors over configurations shows that trivialising $L^{\otimes(n-1)}$ compatibly with the action amounts to giving a nowhere-vanishing function of the $v_i$, homogeneous of degree $2(n-1)$ in each $v_i$, transforming under $g \in \mathrm{GL}_2$ by $\det(g)^{n(n-1)}$ and invariant under renumbering. Precisely, let $Y \subset (\mathbb A^2 \smallsetminus 0)^n$ be the $n$-tuples of pairwise independent vectors and $\Gamma = ((\mathrm{GL}_2 \times \Gm^n)/\{(t, t^{-1}, \dots, t^{-1})\}) \rtimes \Sn_n$. The normal subgroup $\Gm^n$ acts freely on $Y$, with quotient the space of ordered configurations, and $\Gamma/\Gm^n = \mathrm{PGL}_2 \times \Sn_n$; since $[Y/\Gamma] \cong [(Y/N)/(\Gamma/N)]$ for a normal subgroup $N$ acting freely (send a $\Gamma$-torsor $P$ to $P/N$, and inversely $\bar P$ to $\bar P \times_{Y/N} Y$), $[\M/\Sn_n] \cong [Y/\Gamma]$, and a trivialisation of $L^{\otimes(n-1)}$ is a $\Gamma$-invariant unit times $\bigotimes_i (v_i^{\otimes -2} \otimes e_1 \wedge e_2)^{\otimes(n-1)}$, by the Euler sequence \cite[II.8.13]{hartshorne1977}. The function
\[
\prod_{i \ne j}[v_iv_j] \;=\; (-1)^{n(n-1)/2}\prod_{i<j}[v_iv_j]^2
\]
is such a function: each $v_i$ occurs in $2(n-1)$ brackets, it vanishes nowhere on $\M$, and the right-hand side is invariant under $\Sn_n$. This proves~(2).
\end{proof}

\begin{remark}\label{rem:sn}
For $n = 3$ the stack $[M_{0,3}/\Sn_2]$ is $B(\mathbb Z/2)$, whose Picard group is $\mathbb Z/2$, as the theorem says. The same method computes $\Pic[\M/\Sn_n]$. Let $B_n$ be the space of binary forms of degree $n$, and let $H = (\mathrm{GL}_2 \times \Gm)/\{(t, t^n)\}$ act on it by $(g, s)\cdot f = s\,(f \circ g^{-1})$; then $[\M/\Sn_n] \cong [B_n^{\mathrm{sm}}/H]$. Indeed, $H$ acts through $H \to \mathrm{PGL}_2$, whose kernel, isomorphic to $\Gm$, acts by scalars, freely, with quotient the open set of squarefree forms in $\mathbb P^n = \operatorname{Sym}^n \PP$, which is the space of unordered configurations; by the same principle of quotients in stages, both sides are the quotient of the ordered configurations by $\mathrm{PGL}_2 \times \Sn_n$ \cite[\S4]{planat2026}. The characters of $H$ are the $\det^a s^b$ with $2a + nb = 0$, a group isomorphic to $\mathbb Z$. The discriminant, irreducible of degree $2(n-1)$ \cite[\S5]{arsievistoli2004}, has character $\det^{-n(n-1)} s^{2(n-1)}$, which is $2(n-1)$ times a generator when $n$ is even and $n-1$ times a generator when $n$ is odd. The argument of Lemma~\ref{lem:pic} then shows that $\Pic[\M/\Sn_n]$ is cyclic of order $2(n-1)$ for even $n$, as in \cite[Th.~3.6]{gorchinskiyviviani2008}, and of order $n-1$ for odd $n$. By Theorem~\ref{thm:main}(2), $[L]$ generates this group when $n$ is odd, and generates its subgroup of index~$2$ when $n$ is even.
\end{remark}

\section{An elementary version}\label{sec:elementary}

The argument can be phrased without stacks, in the vector model used above. In the same way, a trivialisation of $L_n^{\otimes e}$ compatible with $\Sn_{n-1}$ is a nowhere-vanishing function $F(v_1, \dots, v_n)$ which is homogeneous of degree $2e$ in $v_n$ and of degree $0$ in the other $v_i$, transforms by $\det(g)^e$ under $\mathrm{GL}_2$, and is symmetric in $v_1, \dots, v_{n-1}$.

\emph{Upper bound.} The function
\[
F = \Bigl(\prod_{i<n}[v_iv_n]\Bigr)^{2(n-2)} \Bigm/ \prod_{\substack{i \ne j\\ i,j<n}}[v_iv_j]
\]
has these properties for $e = (n-1)(n-2)$.

\emph{Lower bound.} A trivialisation over $k$ gives one over an algebraic closure, so we may assume that $k$ contains the roots of unity used below. Let $\omega$ be a primitive $(n-1)$-th root of unity, and consider the configuration with $x_n = 0$ and $x_1, \dots, x_{n-1}$ the $(n-1)$-th roots of unity. Write $0 = \langle(0,1)\rangle$ and the other points as $\langle(z,1)\rangle$. The matrix $g = \mathrm{diag}(\omega, 1)$ fixes $(0,1)$ and permutes the vectors $(z,1)$, so $F(gv) = F(v)$ by symmetry, while $F(gv) = \det(g)^e F(v) = \omega^e F(v)$. Hence $\omega^e = 1$. With $\zeta$ a primitive $(n-2)$-th root of unity and the configuration formed by $x_n = 0$, $\infty$ and the $(n-2)$-th roots of unity, the same argument with $\mathrm{diag}(\zeta, 1)$ gives $\zeta^e = 1$. This matrix also multiplies the vector $(1,0)$ of $\infty$ by $\zeta$, which $F$ does not see, since it has degree $0$ in that variable. As $n - 1$ and $n - 2$ are coprime, $(n-1)(n-2)$ divides $e$ (Figure~\ref{fig:rot}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.4, >=stealth]
\begin{scope}
\draw[black!35] (0,0) circle (1);
\foreach \k in {0,...,4} { \fill (\k*72:1) circle (1.6pt); }
\node[right=1pt] at (0:1) {\footnotesize $1$};
\fill (0,0) circle (1.8pt); \node[below left=1pt] at (0,0) {\small $0$};
\draw[->,thick] (0,0) -- (0:0.62) node[pos=0.75, below=1pt] {\footnotesize $v$};
\draw[->,thick,dashed] (0,0) -- (72:0.62) node[pos=0.8, left=2pt] {\footnotesize $\omega v$};
\draw[->,black!60] (12:0.36) arc (12:60:0.36);
\node[align=center] at (0,-1.45) {\small $x_6 = 0$, $x_1, \dots, x_5 \in \mu_5$\\ \small rotated by $z \mapsto \omega z$};
\end{scope}
\begin{scope}[xshift=4.2cm]
\draw[black!35] (0,0) circle (1);
\foreach \k in {0,...,3} { \fill (\k*90:1) circle (1.6pt); }
\node[right=1pt] at (0:1) {\footnotesize $1$};
\fill (0,0) circle (1.8pt); \node[below left=1pt] at (0,0) {\small $0$};
\draw[->,thick] (0,0) -- (45:0.62) node[pos=0.8, right=2pt] {\footnotesize $v$};
\draw[->,thick,dashed] (0,0) -- (135:0.62) node[pos=0.8, left=2pt] {\footnotesize $\zeta v$};
\draw[->,black!60] (57:0.36) arc (57:123:0.36);
\fill (1.3,0.9) circle (1.6pt); \node[right=1pt] at (1.3,0.9) {\footnotesize $\infty$};
\node[align=center] at (0,-1.45) {\small $x_6 = 0$, $x_1 = \infty$, $x_2, \dots, x_5 \in \mu_4$\\ \small rotated by $z \mapsto \zeta z$};
\end{scope}
\end{tikzpicture}
\caption{The two configurations of the lower bound for $n = 6$. The last point is $0$. A rotation permutes the other points and turns the tangent vector $v$ at $0$ into $\omega v$ or $\zeta v$, with $\omega = e^{2\pi i/5}$ and $\zeta = i$. A trivialisation compatible with the renumbering must take the same value at both, so $5 \mid e$ and $4 \mid e$, hence $20 \mid e$ for $L_6$.}\label{fig:rot}
\end{figure}

Both directions, for every $n$, and the corresponding statements for $L$, are formalised in Lean~4 with Mathlib, over any field containing the relevant roots of unity, with $F$ allowed to be any function on the points over that field (theorems \texttt{trivL\_iff} and \texttt{trivLi\_iff} of \texttt{Grothendieck.Folder146}, in the repositories \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs}{Commutator-IO/GrothendieckArchivesProofs}, built on Mathlib and AxiomMath's Stacks library, and \href{https://github.com/Commutator-IO/grothendieck-project-palomar}{Commutator-IO/grothendieck-project-palomar}; they belong to the Lean appendix of \cite{hua2611}). The dictionary between equivariant line bundles on $\M$ and such functions is not formalised, that is, the identification of the equivariant Picard group with the first cohomology of $\Sn$ with values in the units; Mathlib does not have the spaces $\M$.

\section*{Statement on the use of artificial intelligence}
The transcription of folder~146, the search of the literature, the general formula, its proofs, the Lean formalisation and a first draft of this text were produced with language models (Claude Opus~5 and Opus~5.5, Anthropic), under the author's direction. The author checked the proofs and the references, and takes full responsibility for the content. The formal proofs are checked mechanically by Lean.

\section*{Acknowledgements}
The author thanks Dan Edidin for his answer about the odd case, and Michel Planat for pointing out the topological literature. The facsimiles are published by the University of Montpellier, \href{https://grothendieck.umontpellier.fr/}{grothendieck.umontpellier.fr}.


\begin{thebibliography}{9}
\bibitem{arsievistoli2004} A.~Arsie, A.~Vistoli, Stacks of cyclic covers of projective spaces, \emph{Compos.\ Math.} 140 (2004), no.~3, 647--666, \href{https://doi.org/10.1112/S0010437X03000253}{doi:10.1112/S0010437X03000253}.
\bibitem{bigelowbudney2001} S.~J.~Bigelow, R.~D.~Budney, The mapping class group of a genus two surface is linear, \emph{Algebr.\ Geom.\ Topol.} 1 (2001), 699--708, \href{https://doi.org/10.2140/agt.2001.1.699}{doi:10.2140/agt.2001.1.699}.
\bibitem{edidin2026} D.~Edidin, personal communication, e-mail of 28 October 2026.
\bibitem{edidinhu2025} D.~Edidin, Z.~Hu, The integral Chow rings of the stacks of hyperelliptic Weierstrass points, \emph{Michigan Math.\ J.} 76 (2026), no.~5, 1091--1113, \href{https://doi.org/10.1307/mmj/20236479}{doi:10.1307/mmj/20236479}, arXiv:2208.00556.
\bibitem{farbmargalit2012} B.~Farb, D.~Margalit, \emph{A Primer on Mapping Class Groups}, Princeton Mathematical Series 49, Princeton University Press, 2012, \S5.1.3, p.~123.
\bibitem{fultonolsson2010} W.~Fulton, M.~Olsson, The Picard group of $\mathcal M_{1,1}$, \emph{Algebra Number Theory} 4 (2010), no.~1, 87--104, \href{https://doi.org/10.2140/ant.2010.4.87}{doi:10.2140/ant.2010.4.87}.
\bibitem{gorchinskiyviviani2008} S.~Gorchinskiy, F.~Viviani, Picard group of moduli of hyperelliptic curves, \emph{Math.\ Z.} 258 (2008), no.~2, 319--331, \href{https://doi.org/10.1007/s00209-007-0173-9}{doi:10.1007/s00209-007-0173-9}.
\bibitem{hain1995} R.~M.~Hain, Torelli groups and geometry of moduli spaces of curves, in \emph{Current Topics in Complex Algebraic Geometry} (H.~Clemens and J.~Koll\'ar, eds.), MSRI Publications 28, Cambridge University Press, 1995, 97--143.
\bibitem{hartshorne1977} R.~Hartshorne, \emph{Algebraic Geometry}, Graduate Texts in Mathematics 52, Springer, 1977.
\bibitem{hua2611} M.~Hua, Grothendieck Montpellier. Énoncés des lectures modernisées démontrés, Hexagon preprint \href{https://hexagonmath.org/2611.00125}{hexagon:2611.00125}, 2026.
\bibitem{kordek2016} K.~Kordek, Picard groups of moduli spaces of curves with symmetry, \emph{Int.\ Math.\ Res.\ Not.\ IMRN} 2020, no.~23, 9293--9335, \href{https://doi.org/10.1093/imrn/rny247}{doi:10.1093/imrn/rny247}.
\bibitem{mumford1965} D.~Mumford, Picard groups of moduli problems, in \emph{Arithmetical Algebraic Geometry} (Purdue, 1963), Harper \& Row, New York, 1965, 33--81.
\bibitem{pernice2022} M.~Pernice, The integral Chow ring of the stack of 1-pointed hyperelliptic curves, \emph{Int.\ Math.\ Res.\ Not.} 2022, no.~15, 11539--11574, \href{https://doi.org/10.1093/imrn/rnab072}{doi:10.1093/imrn/rnab072}.
\bibitem{planat2026} M.~Planat, Picard groups of marked and unordered configurations on the projective line in arbitrary characteristic, after a table of Grothendieck, preprint, \href{https://arxiv.org/abs/2612.15142}{arXiv:2612.15142}, 2026.
\end{thebibliography}
\end{document}